\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,margin=29mm,top=28mm,bottom=29mm]{geometry}
\usepackage{microtype,needspace}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\Z}{\mathcal Z}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\FP}{\operatorname{FPdim}}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\one}{\mathbf 1}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\M}{\mathcal M}
\newcommand{\U}{\mathcal U}
\newcommand{\HH}{\mathcal H}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\F}{\mathbb F}
\newcommand{\ii}{\mathrm i}

\newcommand{\barS}{\overline S}
\newcommand{\z}{\zeta}
\newcommand{\vct}{\mathbf e}

\newcommand{\bul}{\mathbf 1}

\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}

\hypersetup{pdftitle={Finiteness and modular data for near-group categories over the cyclic group of order seven},pdfauthor={Peter Zhang}}
\title[Near-group categories over $C_7$]{Finiteness and modular data for\\
near-group categories over the cyclic group of order seven}
\author{Peter Zhang}
\date{19 December 2026}
\begin{document}
\begin{abstract}
We obtain the necessary list $0,6,7,14,42$ for the multiplicity in a
complex near-group category over $C_7$. In particular these categories
satisfy rank finiteness. The main step forces all invertibles to lift to
the center. A primitive prime divisor separates the two extreme values
of a modular character from all its interior values. An integral fusion
coefficient then detects the lifts. Two twist moments exclude the large
Pell solutions. For multiplicities $14$ and $42$ we determine the
modular data of the center after passage to a pseudounitary conjugate,
up to complex conjugation and relabeling. The two complementary factors
have ranks $13$ and $22$. The former gives the $C_7$ instance of a
prediction of Grossman and Izumi. The latter gives an admissible datum
with a fusion coefficient of $37$. Existence of either category remains
unsettled by these arguments.
\end{abstract}
\maketitle

\section{Results and conventions}

Let $G=\ZZ/7\ZZ$ with additive notation. We consider fusion
categories over $\CC$ with simple classes $g\in G$ and $X$ and products
\begin{equation}\label{NG}
    g\otimes h=g+h,\qquad
    gX=Xg=X,\qquad
    X^2=\sum_{g\in G}g+mX,\qquad m\in\ZZ_{\ge0}.
\end{equation}
The summand $0\in G$ denotes the tensor unit. Direct sums in a
Grothendieck group will be written additively. We call an invertible
simple of the center lying over $g$ a \emph{lift} of $g$.

\begin{theorem}\label{main}
If \eqref{NG} is categorifiable then
\[
                        m\in\{0,6,7,14,42\}.
\]
There are only finitely many tensor equivalence classes for all $m$
together. For $m=7,14,42$, every invertible has a unique lift.
\end{theorem}

\begin{theorem}\label{rigid}
Suppose $m=14$ or $42$. Pass to any pseudounitary conjugate of
the category and use its positive spherical structure. Its center is
the product of a pointed modular category on $G$ with a modular
category $\M$. The second indicator of $X$ is $1$. The order of the
twist matrix of $\M$ and of the full center is $56$. Up to relabeling
and simultaneous complex conjugation the two modular data are forced.
\begin{enumerate}
\item For $m=14$ the rank of $\M$ is $13$. The data are those of
\cite[Definition 7.1, Conjecture 7.6 and \S7.1.7(3)]{GI}, with the
metric groups specified in Section~\ref{fourteen}.
\item For $m=42$ the rank of $\M$ is $22$. The matrices are given
by \eqref{first}, \eqref{entry}, \eqref{tables}
and Section~\ref{fortytwo}.
\end{enumerate}
\end{theorem}

In particular the possible ranks of the full centers in the two cases
are $91$ and $154$, respectively. We also give a finite exact arithmetic
check of admissibility in Section~\ref{certificate}. Even a realization
of a pair of matrices by a modular category would leave an algebra
and the required fusion rules to be constructed.

The double coset estimate in \cite[Theorem 1.1 and Proposition 3.1]{Rao}
suggests separating the simples of the center that see the pointed
subcategory from those that do not. For \eqref{NG} the pointed
subcategory has two double cosets. In the irrational case the
normalized dimensions of a simple and their quadratic conjugates
recover the number of pointed constituents. The ratio of the two
numbers is a fusion eigenvalue. The important extra information here
comes from separating its endpoint values at a single finite place.

We use the induction and twist computations of
\cite[\S\S2--4, Proposition 6.2]{SWY}, making the particular
identities needed here explicit. The modular representation estimates
and local block argument are closely related to
\cite[Theorem 5.1]{Sch} and \cite[\S\S4, 5, 18]{P6}.
The issue is to obtain lifts without assuming their existence, control
the resulting twist moments simultaneously, and recover the individual
entries left undetermined by the induction data. Neither the
rank-six classification nor any Diophantine conjecture is used.

For a modular category with positive dimensions $d_Y$, write $S$ for
the unitary symmetric modular matrix with positive first row,
$D=\diag(\theta_Y)$ for the twists and $\xi$ for the multiplicative
central charge. We use
\[
 S^2=C,\quad \barS=S^{-1},\quad SDS=\xi D^{-1}SD^{-1},
 \qquad \chi_Y(P)=S_{P,Y}/S_{\one,Y}.
\]
Here $C$ is duality and the balancing formula uses $P^*\otimes Y$.
In particular $\chi_Y(P)$ for invertible $P$ is the inverse of the
monodromy scalar. We use the latter when computing twists. The
$\chi_Y$ are the irreducible characters of the fusion algebra, with
formal codegrees $1/S_{\one,Y}^2$. Both their values on the simple
basis and the formal codegrees are algebraic integers. Inner products
are linear in the second variable.

\section{The character attached to the pointed subcategory}

Write $F\colon\Z(\C)\to\C$ for the forgetful functor and $I$ for its
right adjoint. Put $z=\FP(X)$. For $m>0$ with $z$ rational, $z$
is a positive integer and $z(z-m)=7$, so $m=6$. We treat $m>0$
with $z$ irrational from now on. Thornton \cite[Theorem 1.3]{Th}
allows passage to a pseudounitary conjugate even without a braiding.
We work with this conjugate. The fusion rules and the existence and
number of lifts are invariant under this operation, since the
half-braiding equations and isomorphisms are transported by scalar
conjugation and its inverse. By \cite[Theorem A.6]{Ost}, $m=7k$
with $k$ a positive integer. Put
\begin{gather}\label{parameters}
 s=\sqrt{7k^2+4},\qquad \Delta=7s^2,\qquad
 z=(7k+\sqrt\Delta)/2,\qquad u=1+kz,\\
 N=\FP(\C)=7(1+u)=z\sqrt\Delta,\qquad
 z^2=7u,\qquad u+u^{-1}=2+7k^2 .\notag
\end{gather}
Primes on elements of $K=\QQ(\sqrt\Delta)$ denote quadratic
conjugation. Thus $u'=u^{-1}$ and $N/N'=u$.

For a simple $Y$ of the center let $A_Y$ be the total multiplicity
of group elements in $F(Y)$ and $B_Y=[F(Y):X]$. Then
$d_Y=A_Y+B_Yz$. Call $Y$ \emph{pure} if $A_Y=0$.
We record the branching facts to specify exactly how we use
\cite[Propositions 2.1, 3.1 and Lemma 3.6]{SWY}.

\begin{lemma}\label{branch}
Each unordered pair of distinct elements $g,h$ occurs in a unique
simple with image $g\oplus h\oplus kX$.
For each $g$ there are two more simples with images
$g+b_gX$ and $g+(k-b_g)X$, $0\le b_g\le k$. The twists on the last
two are equal. All simples with $A_Y>0$ are accounted for this way
and have twists in $\mu_7$. Above $0$ the two simples are
$\one$ and $J$ with $d_J=u$. Every pure $W$ satisfies
\begin{equation}\label{div}
                       B_W^2\mid 7s^2 .
\end{equation}
\end{lemma}

\begin{proof}
The pointed subcategory $\D$ is equivalent to $\mathrm{Vec}_G$.
Indeed its rank-one module generated by $X$ trivializes the associator
class, since the module constraint on the stabilizer $G$ gives a
two-cochain with this coboundary. The algebra associated to $\D$ in
$I(\one)$ has dimension $N/7$ and local modules equivalent to
$\Z(\D)$ by \cite[Theorem 4.10 and its proof]{DMNO}.
Under this equivalence $I(g)$ is the underlying object of the
induction of $g$ to $\Z(\D)$. To recall the adjunction argument,
factor $F$ through the relative center $\Z_{\D}(\C)$. The right
adjoint of the second forgetful functor applied to $g$ is the
induction in $\D$ embedded in the relative center. Its underlying
object is $\bigoplus_{h\in G} h g h^*$, in $\D$, and the adjunction
on $\Z(\D)$ identifies it there. The right adjoint of the first
functor forgets the algebra action. This gives
\cite[Proposition 2.1]{SWY}. In particular $I(g)$ is a sum of
seven underlying objects of dimension $2+kz$, one for each
character of $G$. Within each such object the twist is scalar,
given by evaluation of the character on $g$ up to the choice of
inverse convention. Indeed the algebra lies in $I(\one)$ and has
trivial twist by \cite[Theorem 2.5]{Ost}. The induced spherical
structure on the local modules is positive.

Comparison of the coefficients of $1,z$ gives $A_Y\le2$. By
adjunction and $F I(g)=\sum_{T\in\Irr(\C)}TgT^*$,
\[
   \sum_Y [F(Y):g][F(Y):h]=7\delta_{gh}+1 .
\]
Thus six different shared simples occur over each $g$, with two
different group constituents each. Each uses the full integral
coefficient of one of the seven objects just described. That object
could a priori contain pure summands. Such a summand is impossible,
since it would also occur in $I(g)$, contrary to adjunction. The
remaining square sum at $g$ equals two, forcing two multiplicities
one. Both occur in the remaining object and have the same twist.
The unit gives the assertion over $0$. Finally a pure simple has
formal codegree $(N/(B_W z))^2=7s^2/B_W^2$, proving \eqref{div}.
\end{proof}

We will write $g\oplus h$ for the group constituents of a shared
simple. Let $A=\one\oplus J$. Put $x_Y=S_{\one,Y}=d_Y/N$ in the center.
The following computation identifies the row of $J$ via the
forgetful character. It avoids identifying two labels solely by
their dimensions.

\begin{lemma}\label{ratio}
For every simple $Y$ in the center,
\begin{equation}\label{ty}
 S_{J,Y}=x_Y',\qquad
 S_{A,Y}=A_Y/7,\qquad
 t_Y:=\chi_Y(J)=
       \frac{A_Y+(kA_Y-B_Y)z}{A_Y+B_Yz}.
\end{equation}
For pure $Y$, $t_Y=-1$. Otherwise $t_Y$ is a totally positive unit
of norm one between $u^{-1}$ and $u$. Its values at $B_Y=0,kA_Y$
are $u,u^{-1}$ respectively. In particular
\begin{equation}\label{denc}
              1+7b_g(k-b_g)\ \mid\ s^2 .
\end{equation}
\end{lemma}

\begin{proof}
The conjugate dimension character of $\C$ has formal codegree $N'$.
By \cite[Theorem 2.13 and Proposition A.5]{Ost} the corresponding
character through $F$ is indexed by a constituent of $I(\one)$ of
dimension $N/N'=u$. By Lemma~\ref{branch} this is $J$, so
$S_{J,Y}=(u/N)d_Y'=x_Y'$. The dimension character is real, making
the choice of dual convention immaterial. Now
$\Tr_{K/\QQ}(1/N)=1/7$ and $\Tr_{K/\QQ}(z/N)=0$ give the rest of
\eqref{ty}. When $A_Y>0$ the displayed quotient and its conjugate
are positive, inverse, and algebraic integers. The bounds follow by
varying $B_Y$ between $0$ and $k A_Y$. For $A_Y=1$ the integer
$t_Y+2+t_Y^{-1}$ is $s^2/(1+7B_Y(k-B_Y))$.
\end{proof}

There is at most one lift over any $g$ by Lemma~\ref{branch}, since
$k>0$. The image of the group of invertibles is a subgroup, hence
either only $0$ or all of $G$. For $k=1$ the latter is immediate.
In the first case only $\one,J$ give endpoint values of $t_Y$.
We also use
\begin{equation}\label{weightall}
   \sum_Y B_Y^2=[F I(X):X]=14+49k^2 ,
\end{equation}
which follows from $F I(X)=7X+X^3$.

\section{Two modular representation arguments}

We give details of the two estimates used below, including their
hypotheses. The first is the conductor bound of
\cite[Proposition 6.2]{SWY}, based on \cite[Theorem 5.1]{Sch}.

\begin{lemma}\label{fourier}
For the conductor $f$ of the quadratic field $K$ one has
\[
                            f k^2\le \Delta .
\]
\end{lemma}

\begin{proof}
In the center let $n$ be the order of its twists. The canonical
linear representation $\rho$ of $\SL_2(\ZZ/n\ZZ)$ takes
\[
 w=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 U(b)=\begin{pmatrix}1&b\\0&1\end{pmatrix}
\]
to $S,D^b$ respectively. Write $L(t)=U(t)^{\mathsf t}$ for the lower
unipotent (the superscript denotes transpose), and
$H(a)=\diag(a,a^{-1})$. For units $a$ modulo $n$,
$\rho(H(a))=\sigma_a(S)S^{-1}$ by \cite[Theorem II]{DLN}, with
$\sigma_a(\zeta_n)=\zeta_n^a$. Indeed
$H(a)=U(a)wU(a^{-1})wU(a)w^{-1}$. These facts also apply to any
linear modular representation with its own level.
By \eqref{ty} the two rows $\one,J$ are fixed or exchanged without
sign according to the quadratic character $\chi$ of $K$. Thus
$v=(\vct_\one-\vct_J)/\sqrt2$ is fixed by all $U(b)$ and transforms by
$\chi(a)$ under $H(a)$.

Let $P$ project to the $U$-invariants. Then $\norm{PSv}^2$ is the
average over $t\bmod n$ of
$M(t)=\langle v,\rho(L(t))v\rangle$. For fixed $r=\gcd(t,n)$ and
any unit $a\equiv1\bmod r$, choose $b$ with $1+bt=a$. In the identity
\[
        U(b)L(t)=L(t/a)H(a)U(b/a)
\]
take the coefficient at $v$ to obtain $M(t)=\chi(a)M(t/a)$. Since
$t\mapsto t/a$ permutes this class, its sum vanishes unless $f\mid r$,
by the definition of conductor. Only $1/f$ of all residues remain
and $|M(t)|\le1$. Consequently
\[
       k/\sqrt\Delta=(u-1)/N=|\langle v,Sv\rangle|
                    \le\norm{PSv}\le1/\sqrt f .
\]
\end{proof}

The second argument is the modular form of the residue block
calculation in \cite[Lemma 4.2 and Corollary 4.3]{P6}. We need it
also in a nondegenerate factor of a center. We include the argument
from rotations for that reason.

\begin{lemma}\label{blocks}
In a modular category with positive dimensions, fix a prime over $p$
of a cyclotomic splitting field. Group the labels $Y$ into blocks by
equality of the reductions of their characters $\chi_Y$ on every simple.
If $p\mid\ord(\theta_P/\theta_Q)$, then for every block $\mathcal B$,
\begin{equation}\label{ortho}
             \sum_{Y\in\mathcal B} S_{P,Y}\overline{S_{Q,Y}}=0.
\end{equation}
In particular, $S_{P,Y}=0$ if $p\mid\ord(\theta_P)$ and
$1/S_{\one,Y}^2$ is a unit at that prime.
\end{lemma}

\begin{proof}
Call the category $\mathcal T$. For a simple $T$ in it and $l=p^j$,
the dimension of $\operatorname{Hom}(P^*\otimes Q,T^{\otimes l})$
is the unit coefficient of $P Q^* T^l$. By Verlinde this is
\begin{equation}\label{pdimension}
                 \sum_Y S_{P,Y}\overline{S_{Q,Y}}\chi_Y(T)^l .
\end{equation}
Regard $(P^*,Q)$ as an object of
$\Z(\mathcal T)\simeq\mathcal T\boxtimes\mathcal T^{\rm rev}$.
It has twist $\theta_P/\theta_Q$. By
\cite[Lemmas 2.5, 2.7 and Proposition 5.7]{NS2} the rotation of the
above Hom space has $l$-th power the inverse twist, and traces of
all powers belong to a cyclotomic field $\QQ(\zeta_L)$ independent
of $j$. Enlarge $L$ so $p\mid L$. Newton's identities put the
characteristic polynomial in the same field. If the twist has
$p$-part of order $p^b$, $b>0$, each eigenvalue has $p$-part of
order $p^{j+b}$. For large $j$ its orbit over $\QQ(\zeta_L)$
has cardinality divisible by $p^{j+b-v_p(L)}$, by restricting to
that root of $p$-power order. Multiplicities are constant on
orbits. Thus \eqref{pdimension} tends to zero $p$-adically.

Take $j$ through multiples of the residue degree of the splitting
field. The powers in \eqref{pdimension} converge to the
Teichm\"uller lifts of the residues, with zero lifted to zero. The
resulting functions on the simple basis, one per block, are linearly
independent. Indeed their reductions are distinct algebra homomorphisms
of the residue algebra to the residue field and are independent by the
Chinese remainder theorem. A nonzero minor remains nonzero upon lifting.
Taking the limit for each $T$ proves \eqref{ortho}.
When $1/S_{\one,Y}^2$ is a local unit, the primitive idempotent
$S_{\one,Y}^2\sum_T\chi_Y(T^*)[T]$ is locally integral. It separates
$\chi_Y$ from every other character after reduction. Take $Q=\one$
and use $S_{\one,Y}\ne0$.
\end{proof}

\section{Forcing the lifts}

For $k\ge3$, Lemma~\ref{fourier} gives $f\le49+28/k^2\le52.12$.
If $w_0$ is the squarefree part of $7k^2+4$, then $7\nmid w_0$ and
$f$ is $7w_0$ or $28w_0$, the first occurring just when
$7w_0\equiv1\bmod4$. Thus $w_0=1$ or $3$. The latter would give
$3a^2\equiv4\bmod7$, which is impossible. Hence $s$ is an integer,
and reduction modulo four shows $k,s$ are even. We have
\begin{equation}\label{pell}
 K=\QQ(\sqrt7),\qquad (s+k\sqrt7)/2=\epsilon^t,\qquad
 \epsilon=8+3\sqrt7,\qquad u=\epsilon^{2t},\qquad t\ge1 .
\end{equation}
Indeed the left side in the unit equation has norm one and is totally
positive. In $\ZZ[\sqrt7]$ the least such unit greater than one is
$\epsilon$, as is seen by testing coefficients $1,2,3$ of $\sqrt7$.
Dividing by a suitable power of this unit proves generation.
At $t=1$ we get $k=6$, and for $t\ge2$ we have $k\ge96$.

\begin{proposition}\label{biglift}
For every $t\ge2$ in \eqref{pell}, all invertibles lift.
\end{proposition}

\begin{proof}
Put $L_j=(\epsilon^j-\epsilon^{-j})/(\epsilon-\epsilon^{-1})$.
This is the Lucas sequence $L_0=0,L_1=1,L_{j+2}=16L_{j+1}-L_j$.
For even $j\ge8$ it has a prime divisor first occurring at index
$j$, by the primitive divisor theorem in the form
\cite[Theorem 2.5 and Table 1]{SK}. The pair $(16,1)$ is coprime,
nondegenerate and absent from the table. At $j=4,6$ one can take
$127,11$, respectively, by direct recurrence. Choose such a prime
$p$ at $j=2t$. The primes $2,3$ occur at indices $2,3$, and $7$
first occurs at $7$ since $L_j\equiv j\bmod7$. Thus
$p\nmid252=(\epsilon-\epsilon^{-1})^2$. At any prime over $p$,
$\epsilon^2$ has order $2t$, so $\epsilon$ has order $4t$ and
$u\equiv-1$.

Assume only $0$ lifts. For $A_Y>0$ except at $\one,J$,
Lemma~\ref{ratio} gives $t_Y=\epsilon^a$ with $|a|<2t$.
It follows that $1+t_Y$ is a local unit for every such $Y$.
Since $N/d_Y=7(1+t_Y)/A_Y$ and $A_Y=1$ or $2$, all their formal
codegrees are local units. But $N=7(1+u)$ vanishes modulo this prime.
By the Cauchy theorem \cite[Theorem 3.9]{BNRW} applied to $\C$ and
\cite[Theorem 5.5]{NS1}, some central simple $W$ has twist order
divisible by $p$. It is pure by Lemma~\ref{branch}. In the spectral
expansion of the coefficient of $W$ in $A\otimes W$, the pure
columns contribute zero by \eqref{ty}, and the interior columns
vanish by Lemma~\ref{blocks}. Thus
\[
 [A\otimes W:W]=(2+u+u^{-1})\,x_W^2=B_W^2/7 ,
\]
using $S_{J,W}=-x_W$. This is an integer, contradicting
$B_W^2\mid 7s^2$ since $7\nmid s$. The result follows.
\end{proof}

\begin{proposition}\label{smalllift}
For $k=2,6$ all invertibles lift.
\end{proposition}

\begin{proof}
Here $s^2=32,256$, respectively. Assume again that only $0$ lifts.
For $g\ne0$, $0<b_g<k$. For $k=6$ the denominators in \eqref{denc}
at $b_g=1,2,3$ are $36,57,64$, so only the midpoint can occur.
For $k=2$ this is immediate. Therefore $t_Y=1$ at every label with
$A_Y>0$ other than $\one,J$. Subtracting the contributions of these
labels and $\one,J$ from \eqref{weightall} gives
\[
 \sum_{W\ {\rm pure}} B_W^2
       =14+49k^2-k^2-12(k/2)^2-21k^2=14+24k^2 .
\]
By \eqref{div} the $B_W$ are powers of two at most $4,16$ respectively.
The sum is two modulo four, so some $B_W=1$.

We now work at seven. As $z^2=7u$, both $u$ and $u^{-1}$ reduce
to one. The two values of $\chi_Y(J)$ modulo the prime are $1$
for $A_Y>0$ and $-1$ otherwise. Thus the first set is a union of
blocks. For pure $W,Z$ whose twists have distinct $7$-parts,
\eqref{ortho} says that the sum of
$S_{W,Y}\overline{S_{Z,Y}}$ over this set vanishes. Subtract twice
this sum from the Verlinde expansion for $A$ to obtain
\begin{equation}\label{sevenprime}
 [A\otimes W:Z]=(u+u^{-1}-2)\frac{B_W B_Z}{7s^2}
                   =\frac{k^2 B_W B_Z}{s^2}.
\end{equation}
Fix $B_W=1$. Integrality would force $8\mid B_Z$ for $k=2$ and
$64\mid B_Z$ for $k=6$. Both are impossible. Hence all pure twists
have a common $7$-part $\rho$.

Let $\tau$ be the sum of the seven twists on the pairs over a single
group element, one term per pair. The sum of twists on the $21$
shared labels is $(7-\tau)/2$, by the character count of
Lemma~\ref{branch}. Indeed the total sum over the $49$ simple local
modules is $7$, and a shared simple accounts for two such modules.
Write $E_1=\sum_{W\ {\rm pure}} B_W^2\theta_W$. The indicator
formula \cite[Theorem 4.1]{NS1} for $\nu_1(X)=0$ yields
\[
  0=ku+k(1+kz/2)(\tau-1)
       +k(2+kz)(7-\tau)/2+z E_1,\qquad
  E_1=-k^2/2-(k/2)\sqrt\Delta .
\]
This also follows from \cite[Lemma 3.11]{SWY}.
But $E_1=\rho\beta$ with $\beta$ a sum of roots of order prime to
seven. In a sufficiently large cyclotomic field invert the roots
of $7$-power order while fixing the prime-to-seven roots. The
absolute value of $\rho\beta$ is preserved. The automorphism negates
$\sqrt\Delta$, since $\sqrt{-7}$ is a quadratic Gauss sum and
$\ii,\sqrt2$ are fixed. The displayed value changes absolute value,
a contradiction.
\end{proof}

\section{Two twist moments}

We now have all lifts $U_g$ in every remaining irrational case.
Set $q(g)=\theta_{U_g}$, $b(g,h)=q(g+h)/(q(g)q(h))$ and
$\tau_j=\sum_g q(g)^j$. We recall the specialization of
\cite[Propositions 3.8, 4.2, 4.4 and Theorem 4.12]{SWY}.
The six shared simples in $I(\one)$ have monodromy characters with
the $U_g$ running over all nontrivial characters of $G$. In fact the
six nontrivial group characters extend to the fusion ring by sending
$X$ to zero. Their formal codegrees are seven. Theorem 2.13 of
\cite{Ost} identifies the corresponding central characters through
$F$ with these six different summands. Taking inverse characters does
not change the list. The monodromy character of $J$ is trivial.
For a shared simple $Y$ with group constituents $0,h$ and monodromy
character $\lambda$, $U_{-h}Y$ also lies in $I(\one)$. Balancing and
the trivial twist there give $q(h)=\lambda(h)\ne1$. Hence $q$ is
nondegenerate. In fact $q(g)=\exp(2\pi\ii c g^2/7)$ with $7\nmid c$,
by homogeneity of the twist quadratic form. Orthogonality gives
$|\tau_1|=\sqrt7$. Since $2$ is a square and $-1$ a nonsquare modulo
seven,
\[
                     \tau_1=\tau_2=\pm\ii\sqrt7 .
\]
Choose the positive imaginary sign, conjugating the data if necessary.

The pointed subcategory $\E$ generated by the $U_g$ splits off by
\cite[Theorem 3.13]{DGNO}, giving $\Z(\C)=\E\boxtimes\M$ with
$\M=\E'$. Each orbit under translation by $U_g$ has length seven
and a unique representative in $\M$. Equivalently translation
multiplies the monodromy character by $b(g,-)$.
The labels of $\M$ are $\one,J$, three shared labels $Z_g$ indexed
by $g\ne0$ up to sign, and pure labels $W_j$. To see the indexing,
translate the six $Y$ above by the unique $U_g$ canceling $\lambda$.
The equation $q(h)=\lambda(h)=b(g,h)^{-1}$ gives $h=-2g$.
Thus $F(Z_g)$ contains $g,-g$, and the twist of $Z_g$ is $q(g)^{-1}$.
Write
\[
 F(W_j)=c_j X,\qquad \eta_j=\theta_{W_j},\qquad
                   M_l=\sum_j c_j^2\eta_j^l .
\]
The shared simples each have $B_Y=k$, as do the seven translates
of $J$. By \eqref{weightall},
$7M_0=14+49k^2-28k^2$. The sum of the $l$-th twist powers over all
shared simples is $(7-\tau_l)/2$ for $l=1,2$. This follows either
by the count using the local modules or by summing
$q(g)^l\lambda(g)^l$ over $g$ and all nontrivial characters, dividing
by two. The indicator formula \cite[Theorem 4.1]{NS1} is therefore
\[
 N\nu_l(X)=ku\tau_l+k(1+u)(7-\tau_l)/2+z\tau_l M_l .
\]
Using \eqref{parameters} gives the two moments
\begin{equation}\label{mom}
 M_0=2+3k^2,\qquad
 M_l=-k^2/2+\ii s(k/2-\nu_l(X))\quad(l=1,2),\qquad
 \nu_1(X)=0,\quad \nu_2(X)=\pm1 .
\end{equation}

\begin{lemma}\label{budget}
For nonnegative rational weights on roots of unity, let $M_l$ be
their $l$-th moments. If $M_1,M_2\in\QQ(\ii)$ then
\[
         |\re M_1|+|\im M_1|+|\im M_2|\le M_0 .
\]
\end{lemma}

\begin{proof}
Average in a common cyclotomic field over the automorphisms fixing
$\ii$. For a single root the odd part averages to the same real
number of absolute value at most one for powers one and two. The
$2$-part averages independently, using powers congruent to one
modulo four. For order one or two of the $2$-part, only the first
coordinate of the displayed triple can survive. For order four only
the second can survive, for order eight only the third, and for
higher orders none. The sum of the three absolute values for one
averaged root is therefore at most one. Sum with the given weights.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{main}]
For $t\ge2$ in \eqref{pell}, $s$ is integral. Lemma~\ref{budget}
applied to \eqref{mom} gives
$k^2/2+(k-1)s\le2+3k^2$. This contradicts $s>13k/5$ and
$k^2-26k-20>0$ for $k\ge96$. Thus $k=1,2,6$ exhaust the irrational
possibilities with $m>0$. Together with $m=0$ and the integral case
we obtain the stated list. Each ring has finitely many realizations
by \cite[Theorem 2.28]{ENO}.
\end{proof}

\section{The complete weighted twist spectrum}\label{spectrum}

In the remainder take $k=2,6$ and use the normalized $S$ of $\M$.
We have $\sqrt{\FP(\M)}=N/\sqrt7=z s$ and
$S_{\one,W_j}=-S_{J,W_j}=c_j/s$. In particular $c_j^2\mid s^2$.
Put $\z=\exp(2\pi\ii/8)$.

\begin{proposition}\label{weights}
We have $\nu_2(X)=1$. All $\eta_j$ are eighth roots of unity.
The sums of $c_j^2$ at $\z^a$, $a=0,\ldots,7$, are respectively
\begin{equation}\label{wtab}
\begin{array}{c|rrrrrrrr}
       &0&1&2&3&4&5&6&7\\\hline
 k=2&0&4&2&4&2&0&2&0\\
 k=6&6&16&48&0&24&16&0&0 .
\end{array}
\end{equation}
\end{proposition}

\begin{proof}
The formal codegree $s^2/c_j^2$ of a pure label in $\M$ is prime
to seven. By Lemma~\ref{blocks}, its column vanishes on every label
of twist order divisible by seven, including the three $Z_g$.
The squared norm of the pure part of its row is
$1-2c_j^2/s^2>0$, because $c_j^2\le2+3k^2<s^2/2$. Apply the same
lemma to a nonzero pure entry of that row. It follows that
$7\nmid\ord(\eta_j)$. Since $NN'=49s^2$, the Cauchy theorem
\cite[Theorem 3.9]{BNRW} for $\C$ leaves only powers of two.

Let $w_d$ be the weight at roots of exact order $d$. Project the
moments onto the rationals by averaging. From \eqref{mom} we get
\begin{equation}\label{real}
       w_1-w_2=-k^2/2,\qquad w_1+w_2-w_4=-k^2/2 .
\end{equation}
When $k=2$, $M_0=14$ and $M_1=-2+4\ii\sqrt2$. Projecting to
$\QQ(\z)$ kills all first powers of order greater than eight.
Since $\ii\sqrt2=\z+\z^3$, the net weights at $\z,\z^3$ after
subtracting opposite roots are four each. Thus $w_8\ge8$.
By \eqref{real} also $w_1+w_2\ge2$ and $w_4\ge4$. Equality is forced
throughout. Now $M_2\in\QQ(\ii)$, which forces $\nu_2(X)=1$.
The imaginary rational coefficient in $M_1$ is zero, so $\ii$ and
$-\ii$ have weight two each.

For $k=6$, $M_0=110$, $M_1=-18+48\ii$ and
$M_2=-18+16(3-\nu_2(X))\ii$. Averaging over $\QQ(\ii)$ gives
$w_4\ge48$ and $w_8\ge16(3-\nu_2(X))\ge32$. Now \eqref{real}
gives $M_0\ge2\cdot48-18+32=110$. All bounds are equalities,
$\nu_2(X)=1$, and the order-four part is supported on $\ii$.
Every primitive eighth root present squares to $\ii$, and their
first powers sum to zero with weights. This proves \eqref{wtab}.
\end{proof}

In particular the twist order is $56$, since both $8$ and $7$
occur. The pointed factor has central charge $\ii$ and the center
has charge one, so $\xi_\M=-\ii$. By \eqref{ty} and the preceding
vanishing we have
\begin{equation}\label{first}
\begin{aligned}
 S_{\one,\one}=S_{J,J}&=(1/\sqrt7-k/s)/2,&
 S_{\one,J}&=(1/\sqrt7+k/s)/2,\\
 S_{\one,Z_g}=S_{J,Z_g}&=1/\sqrt7,&
 S_{\one,W_j}=-S_{J,W_j}&=c_j/s,\\
 S_{Z_g,W_j}&=0,&
 S_{Z_g,Z_h}&=(b(g,h)+b(g,h)^{-1})/\sqrt7 .
\end{aligned}
\end{equation}
The last entry is \cite[\S4.3, equation (41)]{SWY} in unitary
normalization. A direct check is useful. On the span of
$p_+=(\vct_\one+\vct_J)/\sqrt2$ and the three $Z_g$, these entries
are the even part of the Fourier matrix on $G$ with pairing $b$ and
twist $q^{-1}$. They satisfy $SDS=-\ii D^{-1}SD^{-1}$ by completing
the square. The entries are uniquely determined even without the
branching formula for this block. The vectors $p_+,Sp_+,DSp_+$ and
$D^{-1}Sp_+$ span it by the Vandermonde determinant on the three
distinct nontrivial twists. The images of the first three under $S$
are known from the first two rows, $S^2$ and the modular relation.
The fourth follows by conjugation because $C$ fixes $DSp_+$,
$Sp_+$ is real, and $\barS=SC$.

\section{Resolving the weighted rows}\label{weightedrows}

Set
\[
  v=(\vct_\one-\vct_J)/\sqrt2,\qquad
  x_a=\sum_{\eta_j=\z^a}c_j\vct_{W_j},\qquad h_a=\norm{x_a}^2 .
\]
The $h_a$ were determined in \eqref{wtab}. The space $\U$ spanned by
$v$ and all pure basis vectors is the orthogonal complement of the
four-dimensional block above. It is $S,D$-invariant, with
\begin{equation}\label{sv}
     Sv=\alpha v+\frac{\sqrt2}{s}\sum_a x_a,\qquad \alpha=-k/s .
\end{equation}
We will determine $Sx_a$ even when the number of labels at $\z^a$
is still unknown.

\subsection{The level-eight relations}
The linear representation has generators $S,t=-\ii D$, since
$(-\ii)^3\xi_\M=1$. The order of $t$ is $56$ and the representation
factors modulo $56$ by \cite[Theorem II]{DLN}. On $\U$ we have
$t^8=1$. Thus the whole factor at seven acts trivially there, since
$U(8)$ generates the upper unipotents at seven and its conjugates
generate the group. We may work modulo eight.

For an odd $a$ take a lift equal to one modulo seven, and use
$\sigma_a(\z)=\z^a$ with this lift. On $v$, $H(a)$ acts by
$\chi(a)=s/\sigma_a(s)$. Indeed apply $\sigma_a$ to the difference of the
first two rows in \eqref{first}. The common $1/\sqrt7$ terms cancel,
and every remaining term is proportional to $1/s$. Hence
$v^{\mathsf t}\sigma_a(S)=\chi(a)v^{\mathsf t}S$, by taking the
linear combination after applying the automorphism. The identity
$\rho(H(a))=\sigma_a(S)S^{-1}$ and unitarity give the assertion.
This argument allows a sign on individual rows when $\ii$ and
$\sqrt7$ both change sign. In particular
$\varepsilon=\chi(5)$ is $-1,1$ for $k=2,6$ respectively.

For $R_l=SD^lS$, put $u_l=\langle v,R_lv\rangle=(k^2+2M_l)/s^2$.
For odd $l$ the identity
$wU(l)w=U(-l)wH(l)U(-l)$ modulo eight shows that
$R_l v$ is proportional to $D^{-l}Sv$. Comparing the $v$ coordinate
gives
\[
                       R_l v=(u_l/\alpha)D^{-l}Sv .
\]
For $g_l=wU(l)w$ one checks modulo eight that
\[
 g_2^{-1}U(2)g_2=H(5)U(2),\qquad
 g_4^{-1}U(1)g_4=H(5)U(5).
\]
Since $t^5v=tv$, conversion from $t$ back to $D$ gives
\begin{equation}\label{stabil}
       D^2R_2v=\varepsilon R_2v,\qquad DR_4v=\varepsilon R_4v .
\end{equation}

\subsection{No loss of norm}
The two inner products
\[
       \langle Sv,R_l v\rangle=\alpha,\qquad
       \langle Sv,D R_2v\rangle=-\alpha
\]
follow from unitarity, $S^*v=Sv$, and
$SDSD^2S=-D^{-2}SD^{-1}$. For $l=2$, \eqref{stabil} allows only
two phases. The two inner products determine both projections onto
the corresponding $x_a$. For $l=4$ the first suffices. More explicitly
write the projection as $u_l v+\sum_a y_a x_a$. The equations are
$\alpha u_l+(\sqrt2/s)\sum_a h_a y_a=\alpha$, and for $l=2$
the same left side with $y_a$ replaced by $\z^a y_a$ equals $-\alpha$.
We obtain
\begin{equation}\label{projection}
\begin{array}{c|c|c|l|c}
 k&l&u_l& (a,y_a)\text{ for nonzero terms}&
                    |u_l|^2+\sum_a h_a|y_a|^2\\ \hline
 2&2&0 &(2,-(1+\ii)/(2\sqrt2)),\ (6,-(1-\ii)/(2\sqrt2))&2(2/4)\\
 2&4&0 &(4,-1/\sqrt2)&2/2\\
 6&2&\ii/4 &(0,\ii/(4\sqrt2)),\ (4,-1/(4\sqrt2))&1/16+30/32\\
 6&4&1/2 &(0,-1/(2\sqrt2))&1/4+6/8
\end{array}
\end{equation}
Each squared norm equals one. Since $R_l$ is unitary, there is no
orthogonal remainder. Also $R_0v=v$ and $R_6v=\overline{R_2v}$,
using $C v=v$ and $C D=D C$. Fourier inversion now gives
\begin{equation}\label{invert}
 S x_a=\frac{s}{\sqrt2}
    \left(\frac18\sum_{l=0}^7\z^{-al}R_lv-\delta_{a0}\alpha Sv\right).
\end{equation}
In particular the span of $v$ and the $x_a$ is invariant.

\subsection{The row sums}
Let $\HH$ be the orthogonal complement of this last span in $\U$,
and let $E$ be the operator $S|_{\HH}$ extended by zero. Then for
$\eta_j=\z^a$, $\eta_l=\z^b$,
\begin{equation}\label{entry}
                      S_{W_j,W_l}=c_j c_l B_{ab}/s+E_{jl}.
\end{equation}
The coefficient of $x_a$ in $Sx_b$ is $h_b B_{ab}/s$. For clarity,
if $r_{la}$ denotes the coefficient of $x_a$ in $R_lv$, the entries
are given by
\[
  B_{ab}=\frac{s^2}{8\sqrt2 h_b}
       \sum_{l=0}^7\z^{-bl}r_{la}
       -\delta_{b0}\frac{s\alpha}{h_b}.
\]
Substitution of \eqref{sv}, \eqref{projection} and the odd powers
gives the following two matrices in the indicated phase order.
\begin{equation}\label{tables}
\begin{array}{c|c|c}
 k& a,b & B\\\hline
 2&(1,2,3,4,6)&
 \begin{pmatrix}0&-1&0&1&1\\-1&1&1&-1&1\\0&1&0&1&-1\\1&-1&1&-1&-1\\1&1&-1&-1&1\end{pmatrix}\\[6pt]
 6&(0,1,2,4,5)&\displaystyle\frac16
 \begin{pmatrix}-2&6&-2&-2&6\\6&-3&0&0&3\\-2&0&0&2&0\\-2&0&2&-2&0\\6&3&0&0&-3\end{pmatrix}
\end{array}
\end{equation}

\section{Indicators, multiplicities and the residual representation}

By \cite[Proposition 6.1]{NS2} and Verlinde the second indicator in
$\M$ is
\[
    \nu_2(Y)=\sum_j\overline{\chi_j(Y)}\,|(R_2)_{j,\one}|^2 .
\]
Indeed insert the Verlinde formula for $N^Y_{kl}$ in the sum of
$N^Y_{kl} S_{\one,k} S_{\one,l}(\theta_k/\theta_l)^2$
and use duality on one of the two indices. Since the result is
real we can equivalently conjugate the whole sum.

The $p_+$ and $v$ diagonal entries of $R_2$ are
$\overline{\tau_2}/7=-\ii/\sqrt7$ and $\ii(k-2)/s$ respectively.
So the squared absolute values in the first two positions of the
unit column are
$(1/\sqrt7\mp(k-2)/s)^2/4$, in that order. For $Y=W_j$ the two
corresponding character values are $c_jz,c_jz'$, and at the three
$Z_g$ they vanish. From \eqref{projection} the pure label $W_l$
contributes the squared absolute value $4c_l^2/s^2$ if its phase
index belongs to $L$, zero otherwise, where
$L=\{2,6\}$ for $k=2$ and $L=\{0,4\}$ for $k=6$. Since $Ex_b=0$,
\begin{equation}\label{indic}
 \frac{\nu_2(W_j)}{c_j}
  = \frac{k}{4}+\frac{7k(k-2)^2}{4s^2}-\frac{k-2}{2}
    +\frac{4}{s^2}\sum_{b\in L}h_b B_{ab}.
\end{equation}
The numbers in the orders of \eqref{tables} are
\[
 \begin{array}{c|ccccc}
 k=2&1/2&1&1/2&0&1\\
 k=6&0&1/4&1/4&0&1/4 .
 \end{array}
\]
A simple has second indicator zero exactly when it is not self-dual,
and otherwise its value is $\pm1$. Duality preserves twist and
dimension. Together with \eqref{wtab} this gives the following.

\begin{itemize}
\item For $k=2$ the twists $\z,\z^3$ each have a single label with
$c=2$. The twists $\ii,-\ii$ each have two labels with $c=1$.
All six labels are self-dual. At $-1$ there is one dual pair
with $c=1$, giving total rank $13$.
\item For $k=6$ the twists $\z,-\z$ each have one label, and
$\ii$ has three labels, all self-dual with $c=4$. The weight six
at $1$ consists of three dual pairs with $c=1$, since each pair
uses weight at least two and a pair with $c\ge2$ would already
use eight. At $-1$ there are $d$ dual pairs with
$\sum_{\rm pairs} c^2=12$.
\end{itemize}

\begin{lemma}\label{residual}
The entries of $E$ belong to $\QQ(\ii)$. On the real subspace fixed
by duality its matrix is real, and on the real subspace negated by
duality its matrix is purely imaginary. For $k=6$ we have $d=3$,
each pair at $-1$ has $c=2$, and the total rank is $22$.
\end{lemma}

\begin{proof}
On $\HH$ the twists have order dividing four, so $t^4=1$ there.
The representation on $\HH$ factors modulo four. Indeed the kernel
of reduction from level eight consists of $I+4X$ with
$\Tr(X)=0$ over $\F_2$. The conjugates of $U(4)$ span these
three directions, since the elementary upper and lower matrices
over $\F_2$ and the all-ones matrix are conjugate and independent.
For every unit $a$ modulo $56$ congruent to one modulo four,
$\rho(H(a))$ acts trivially on $\HH$. The projection onto $\HH$
is rational, being zero off the pure labels and given there by
subtracting $x_a x_a^{\mathsf t}/h_a$ within each nonempty group.
Thus $\sigma_a(S)=\rho(H(a))S$ fixes $E$ after this projection.
This proves the field assertion. The reality statements follow
from $\barS=SC$.

Suppose $k=6$. On the duality-positive part of $\HH$, the
multiplicities of the $t$ eigenvalues $-\ii,\ii,1$ are $2,d-1,2$.
Put $X_0=t^2$ and $Y_0=St^2S^{-1}$. These are commuting involutions
modulo four. The element $S$ exchanges them, and
$tY_0t^{-1}=X_0Y_0$ since the corresponding matrices agree up to
$-I$, acting trivially on this part. Thus $t$ exchanges the two
$Y_0$ eigenspaces inside $X_0=-1$. Its trace there is zero, forcing
$d=3$. The three positive squares summing to twelve are all four.

The three nontrivial simultaneous eigenspaces of $(X_0,Y_0)$ now
have dimension two each, leaving no trivial eigenspace. Hence $S$
takes $t=1$ onto $(X_0,Y_0)=(-1,1)$, orthogonal to the $t=1$
space and to its own $t$ image. In particular its two projections
to $t=\pm\ii$ are isometries scaled by $1/\sqrt2$. Indeed on
$X_0=-1$ the spectral projections are $(I\mp\ii t)/2$, and the
compression of $t$ to $Y_0=1$ there is zero.
\end{proof}

\section{Multiplicity fourteen}\label{fourteen}

The space $\HH$ has the three normalized difference vectors of the
two-label groups at twists $\ii,-\ii,-1$. The eigenvalues of $t$ in
this order are $1,-1,\ii$. The last vector is duality-negative.
On its line $S=\ii$ by $StS=t^{-1}St^{-1}$. On the first two
vectors $S$ is a real rational symmetric involution by
Lemma~\ref{residual}. If it has an off-diagonal entry $b_0\ne0$, its
diagonal entries are $a,-a$. The off-diagonal part of the same
relation gives $2ab_0=-b_0$. Thus $a=-1/2$ and $b_0^2=3/4$,
contradicting rationality. The diagonal case forces the respective
scalars $1,-1$. This determines all of $E$ and hence all entries
by \eqref{entry}.

We check the correspondence with \cite[Definition 7.1]{GI} explicitly.
The two metric groups in that notation can be taken to be
\begin{equation}\label{gi}
  \Gamma=C_7,\qquad q_2=\overline q,\qquad
  G_1=C_2\times C_4,\qquad q_1(x,y)=\ii^{x^2}\z^{y^2}.
\end{equation}
The normalized Gauss sums of $q_1,q_2$ are $\ii,-\ii$.
The nonzero elements $(1,0),(1,2),(0,2)$ of $G_1[2]$ correspond to
the three pairs in order. Take $(0,1),(1,1)$ for the remaining
nonzero classes modulo sign, and use the nonzero classes of $\Gamma$
modulo sign for $Z_g$. In the cited definition the constants are
$1/\sqrt8,1/\sqrt7,\ii$. The pairing of $q_1$ is
$\beta((x,y),(x',y'))=(-1)^{xx'}\ii^{yy'}$.
Between two doubled labels $(a,\epsilon),(a',\epsilon')$ the entries
are
\[
  -\beta(a,a')/(2\sqrt8)-\ii q_1(a)\epsilon\epsilon'\delta_{aa'}/2 .
\]
The second term gives exactly the three difference eigenvalues.
The entries from the two undoubled order-eight twists to the pairs
are $-\beta/\sqrt8$, while between these two labels, including on
the diagonal, they vanish because $\re\beta=0$. These are precisely
\eqref{tables} and \eqref{entry}. The remaining entries agree with
\eqref{first}. The pointed factor in \cite[Conjecture 7.6]{GI}
uses $\overline{q_2}=q$. This identifies the predicted datum and
establishes its necessity in the stated convention.

\section{Multiplicity forty-two}\label{fortytwo}

By Lemma~\ref{residual} the pure labels can be named
\[
 A_j^\pm\ (1,1),\quad B_j^\pm\ (-1,2),\quad C_j\ (\ii,4)
 \quad(1\le j\le3),\qquad P\ (\z,4),\quad Q\ (-\z,4),
\]
where the entries in parentheses are $(\theta,c)$, and each
$\pm$ indicates a dual pair. We claim the following formulas up to
relabeling. Entries involving $P,Q$ have $E_{jl}=0$ in \eqref{entry}.
For all other pure labels the real parts are given by
\begin{equation}\label{realtab}
\begin{array}{c|ccc}
 & A_l & B_l & C_l\\\hline
 A_j&1/16-\delta/4&-1/8+\delta/4&(2\delta-1)/4\\
 B_j&&-\delta/4&\delta/2\\
 C_j&&&0
\end{array}
\qquad(\delta=\delta_{jl}),
\end{equation}
independently of the signs. The imaginary parts occur only between
members of dual pairs and are $\epsilon\epsilon'L_{jl}/2$ using
pair indices in the order $A_1,A_2,A_3,B_1,B_2,B_3$, where
\begin{equation}\label{imagtab}
 \begin{gathered}
 L=\begin{pmatrix}X_1&Y_1\\Y_1^{\mathsf t}&Z_1\end{pmatrix},\qquad
 D_0=4Y_1=\begin{pmatrix}0&2&2\\2&0&-2\\2&2&0\end{pmatrix},\\
 X_1=-I+D_0D_0^{\mathsf t}/8,\qquad Z_1=I-D_0^{\mathsf t}D_0/8 .
 \end{gathered}
\end{equation}

\subsection{Real parts}
Entries in rows $C_j$ at $A_l^\pm,B_l^\pm$ are real rational by
\eqref{entry} and Lemma~\ref{residual}. The values $4S_{Y,C_j}$
are characters and hence algebraic integers. Thus
\[
           U_{jl}=4S_{C_j,A_l^+},\qquad V_{jl}=4S_{C_j,B_l^+}
\]
give integral matrices. Their row and column sums are $-1,2$,
respectively, from \eqref{tables}. Restricted to the planes of
coordinate sum zero, each is twice an isometry by the end of
Lemma~\ref{residual}. Indeed passage to the normalized pair sums
contributes a factor $\sqrt2$, and the two projections there have
length scale $1/\sqrt2$. It follows that
\[
            UU^{\mathsf t}=4I-\bul\bul^{\mathsf t},\qquad
            VV^{\mathsf t}=4I
\]
with $\bul$ the all-ones vector. An integral row of squared norm
three and sum $-1$ is a permutation of $(1,-1,-1)$. For squared norm
four and sum two it is a permutation of $(2,0,0)$. The Gram
conditions allow independent reorderings of the $A$ and $B$ pairs
to put $U=2I-\bul\bul^{\mathsf t}$ and $V=2I$.

On the three sum-zero planes of the duality-positive part of $\HH$,
ordered $A,B,C$, the last block row of $S$ is
$(I/\sqrt2,I/\sqrt2,0)$. Symmetry and $S^2=I$ force the upper
two-by-two block to be
$\left(\begin{smallmatrix}H&-H\\-H&H\end{smallmatrix}\right)$.
The $C,A$ block in $StS=t^{-1}St^{-1}$ gives $-2\ii H=\ii I$,
hence $H=-I/2$. Adding the contributions in \eqref{tables} gives
\eqref{realtab}.

\subsection{Imaginary parts}
Use the six normalized difference vectors, and write $S=\ii L$,
$t=\ii D_1$ with $D_1=\diag(-I_3,I_3)$ there. Then $L$ is a rational
symmetric involution and $L D_1 L=D_1 L D_1$. With the indicated
blocks of $L$, these equations imply
\[
 X_1=-I+2Y_1Y_1^{\mathsf t},\quad
 Z_1=I-2Y_1^{\mathsf t}Y_1,\quad X_1Y_1-Y_1 Z_1=Y_1.
\]
Thus $D_0=4Y_1$ satisfies $D_0D_0^{\mathsf t}D_0=12D_0$. Its
entries are integers. Indeed $8S_{A_j^+,B_l^+}$ is an algebraic
integer in $\QQ(\ii)$ with imaginary part $(D_0)_{jl}$.

There is a useful small set of Verlinde constraints. Consider the
two multiplicities of $C_i$ in $A_l^+\otimes A_l^\pm$. The
contribution using only real parts is $(1+\delta_{li})/2$.
For detail, the $\one,J$ columns give $7\cdot6\cdot4/256$,
the $Z_g,P,Q,C_j$ columns give zero, and the rest give
\[
     8\sum_b(1/16-\delta_{lb}/4)^2(2\delta_{ib}-1)
                     +8(-1/8+\delta_{li}/4)^2 .
\]
Linear imaginary terms cancel in dual pairs. Including their
quadratic contributions, the two nonnegative integers are
\begin{equation}\label{positive}
\begin{aligned}
 &\frac{1+\delta_{li}}2\ \pm\Delta_{li},\\
 \Delta_{li}
   &=2\sum_b(X_1)_{lb}^2-4(X_1)_{li}^2-2(Y_1)_{li}^2\\
   &=1-(X_1)_{ll}-4(X_1)_{li}^2-2(Y_1)_{li}^2 ,
\end{aligned}
\end{equation}
where the plus sign is for equal signs of the factors.

Let $d$ be the squared norm of row $l$ of $D_0$, and put
$a=|(D_0)_{ll}|$. Its nonzero singular values are $\sqrt{12}$,
so $a^2\le d\le12$ and the sum of the three squared row norms
is a multiple of twelve. Taking $i=l$ in \eqref{positive} gives
\[
                 -2+7d/8-d^2/16-a^2/8\in\{-1,0,1\}.
\]
For $a=0,1,2,3$ the possible $(d,a)$ are
$(4,2),(6,0),(8,0),(10,2),(12,2)$.
The cases $6,10$ require $d-a^2=6$ to be a sum of two squares.
Thus a row has entries $0,\pm2$ and is supported either on its
diagonal, on the two off-diagonal positions, or on all three.
A row of squared norm twelve must be orthogonal to the others,
since $12I-D_0D_0^{\mathsf t}$ is positive semidefinite with
a zero diagonal entry there. It cannot be orthogonal to a row
of squared norm four or twelve. But $12+8+8$ is not a multiple
of twelve. Only three rows of squared norm four or three of
squared norm eight remain. The first would give a diagonal matrix
violating the cubic equation.

We conclude that $D_0$ has rank two and zero diagonal, with all
other entries $\pm2$. Signs of rows and columns may be changed by
exchanging members of the six dual pairs. The bipartite graph of
the support is a six-cycle. Prescribe signs along a spanning tree,
after which determinant zero determines the last sign. This gives
exactly \eqref{imagtab}. Together with the preceding section it
proves Theorem~\ref{rigid}.

\section{Admissibility and the scope of the computation}\label{certificate}

\begin{proposition}\label{admitdata}
The two pairs $(S/S_{\one,\one},D)$ for $\M$ specified above are
admissible modular data in the sense of \cite[Definition 2.7]{Low}.
The rank-$22$ pair has largest fusion coefficient $37$.
\end{proposition}

\begin{proof}[Finite arithmetic verification]
The formulas preceding this section specify matrices independently
of categorical existence. Choose $q(g)=\exp(2\pi\ii g^2/7)$. We give
the verification procedure and include executable versions in the
accompanying files. Use the integral basis $1,x,\ldots,x^{23}$
with $x=\exp(2\pi\ii/56)$ and
\[
           x^{24}=x^{20}-x^{16}+x^{12}-x^8+x^4-1 .
\]
Thus $\z=x^7$, $\ii=x^{14}$, $\sqrt2=\z+\z^{-1}$ and
$\sqrt7=-\ii\sum_g x^{8g^2}$. Store $H=112S$ and
$D_{aa}=x^{e_a}$. The inverses $b_a=1/S_{\one,a}$ in label order
are $\sqrt7(1+u),\sqrt7(1+u^{-1}),\sqrt7,s/c_j$, with the last
two entries repeated over their respective groups. All array
entries here are cyclotomic integers. For each of the two matrices
perform the following loops, checking exact division coefficient
by coefficient.
\begin{enumerate}
\item Match the conjugate of each row to obtain $C$ and check
$C^2=I$, $e_{C a}=e_a$, $H^{\mathsf t}=H$, $H^2=112^2 C$ and
$HDH=-112\ii D^{-1}HD^{-1}$. These give unitarity and the modular
relation, with Gauss sums $\mp\ii/S_{\one,\one}$. The unnormalized
first row is $1,u,1+u,c_jz$ by label groups and is positive.
\item Put $X_{ja}=H_{ja}b_a/112$. Form
\[
    N_{ij}^l=112^{-2}\sum_a H_{ia}X_{ja}\overline{H_{la}}
\]
for each ordered triple. Test that all nonconstant coefficients
vanish and that the constant is nonnegative. Check
$N_{ij}^{\one}=\delta_{C i,j}$ and
$\sum_l N_{C i,j}^l H_{\one,l}x^{e_l}=x^{e_i+e_j}H_{ij}$.
\item For $0\le m<56$ and each $l$, form
\[
   112^{-2}\sum_{a,b}N^l_{ab}H_{\one,a}H_{\one,b}x^{m(e_a-e_b)} .
\]
Test integrality and at $m=2$ test that the square equals
$\delta_{C l,l}$. Periodicity suffices for all integer $m$.
\item For each of the $24$ units $r\bmod56$ match the columns
of $\sigma_r(X)$ with those of $X$. Check that the matching
$\pi_r$ is a permutation and
$e_{\pi_r(a)}=r^2e_a\bmod56$. The unnormalized $S$ generates the
same field as $X$, since the dimensions are the unit column of
$X$. Its Galois group acts faithfully by these permutations.
Any $r$ in the kernel has $r^2=1\bmod56$, as the twist order is
$56$. This proves both Galois group conditions.
\end{enumerate}
The remaining Cauchy condition follows from
$\FP(\M)=7(1+u)^2=7us^2$ as a formula for the sum of squares,
with $u$ a unit and $s^2=32,256$. Its prime ideal support is exactly
that of $56$. The integer tests give
\[
\begin{array}{c|r|r|r|r}
 k&\text{rank}&\text{ordered triples}&\max N_{ij}^l&
                         \text{indicator entries}\\\hline
 2&13&2197&5&728\\
 6&22&10648&37&1232 .
\end{array}
\]
The numerical tests are carried out by the following files.
\begin{verbatim}
checkSevenData.mjs
sevenCongruence.mjs
\end{verbatim}
The second file also checks associativity, the Vafa relations,
and the congruence action by traversal of the $336$ and $384$ elements
of the local groups at seven and eight. These are additional checks.
\end{proof}

\subsection{AI assistance statement}
ChatGPT Astra 6.2 assisted with the drafting and editing of this
article.

\end{document}